\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,microtype,needspace,etoolbox}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\hypersetup{pdftitle={No finite set of links classifies modular categories},pdfauthor={Zirun Nie},pdflang={en}}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\pretocmd{\section}{\Needspace{9\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{6\baselineskip}}{}{}
\newcommand{\kk}{\mathbb F_p}
\newcommand{\C}{\mathcal C}

\newcommand{\Z}{\mathcal Z}
\newcommand{\VectG}{\mathrm{Vec}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\im}{\operatorname{im}}

\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\begin{center}
{\fontsize{18bp}{22bp}\selectfont\bfseries
No finite set of links classifies modular categories\par}
\vspace{6pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 1.0, 29 December 2026
\end{center}

\noindent\textbf{Abstract.}
We disprove the speculation of Bonderson, Delaney, Galindo, Rowell, Tran and Wang
that a fixed finite collection of colored links can classify modular categories.
For each \(n\ge6\) we construct two inequivalent unitary modular categories
whose first distinguishing link has exactly \(n\) components. One bijection
of simple objects identifies all colored link invariants in every closed
oriented three-manifold for which the link exterior has first Betti number
less than \(n\) over \(\kk\), with any prescribed prime \(p\ge5\).
The empty link is allowed. The categories are twisted and untwisted doubles
of the same group of exponent \(p\) and nilpotency class three. The third
layer of the group makes local trivializations of a cocycle compatible
with the colors. A pure braid followed by its mirror detects the global
obstruction. Zero surgery on this link distinguishes an arbitrarily
large finite family satisfying the same agreement.

\section{The number of components needed for separation}

Bonderson, Delaney, Galindo, Rowell, Tran and Wang
\cite[p.~4066]{BDGRTW} proposed that the values of a finite collection
of links in \(S^3\), with all choices of simple colors, might give a
complete invariant of modular categories. Their Whitehead-link matrix
distinguishes the original order-\(55\) examples of Mignard and
Schauenburg \cite{MS} when added to the modular data. Kulkarni,
Mignard and Schauenburg \cite{KMS} distinguished the full family using
the Borromean tensor and the twists. Luo and Tian
\cite[Main Theorem]{LT} constructed inequivalent categories agreeing
on all links with at most two components. Their separating surgery
uses three components \cite[Theorem 7.1]{LT}.

We show that the required number of components is unbounded, even at
fixed twist order. Throughout, links are framed and oriented, and a
single matching of colors is used for all links. For a modular category
\(\C\), write \(F_{\C}(L;\mathbf X)\) for the ribbon evaluation in
\(S^3\), normalized so that the empty link has value \(1\).
We write \(Z_{\C}(M,L;\mathbf X)\) for the corresponding
Reshetikhin--Turaev invariant, with \(Z_{\C}(S^3)=1/\mathcal D\)
for the positive total quantum dimension \(\mathcal D\). Set
\[
 b_p(M,L)=\dim_{\kk}H_1(M\setminus L;\kk).
\]

\begin{theorem}\label{thm:main}
For every prime \(p\ge5\) and every \(n\ge6\) there are a group \(G\)
of exponent \(p\) and class three, of order at most
\(p^{n(n-1)-1}\), and a normalized \(3\)-cocycle \(\omega\) on \(G\)
with the following properties. The unitary modular categories
\[
 \C_0=\Z(\VectG_G),\qquad \C_1=\Z(\VectG_G^\omega)
\]
have twists of order dividing \(p\).
There is a unit-preserving bijection \(\Lambda:\Irr(\C_0)\to\Irr(\C_1)\)
such that
\begin{equation}\label{eq:agreement}
 Z_{\C_0}(M,L;\mathbf X)=Z_{\C_1}(M,L;\Lambda\mathbf X)
 \qquad\text{if } b_p(M,L)<n
\end{equation}
for all connected closed oriented \(M\) and all simple colors.
In \(S^3\) equality holds even for arbitrarily many components if
fewer than \(n\) distinct simple colors are used.

There is an algebraically split, zero-framed closure \(L_n\) of a pure
\(n\)-strand braid for which, with \(\Omega_i=\bigoplus_{X\in\Irr(\C_i)}
 X^{\oplus\dim X}\) on every component,
\begin{equation}\label{eq:strict}
 0<|F_{\C_1}(L_n;\Omega_1)|<F_{\C_0}(L_n;\Omega_0).
\end{equation}
Moreover \(F_{\C_s}(L_n;X,\ldots,X)=(\dim X)^n\) for every simple
\(X\) of \(\C_s\), \(s=0,1\). In particular the two categories are
braided inequivalent.
\end{theorem}

Indeed, the diagonal entries of the tensor of \(L_n\) recover the
dimensions. Any permutation matching that tensor would preserve
the sums in \eqref{eq:strict}. A braided equivalence also preserves
the canonical positive ribbon structures. The smallest separating
component count is therefore exactly \(n\), as is the smallest number
of distinct simple colors needed to show disagreement under
\(\Lambda\). Zero surgery on \(L_n\) gives a separating
closed manifold with \(b_p(M,\varnothing)=n\), also sharp.
The theorem concerns a uniform finite set over all ranks.
The unrestricted reconstruction problem has a different quantifier.
Lai and Feng \cite{LF} report reconstruction of unitary modular
categories from the partition functions of all closed oriented
three-manifolds. Such reconstruction allows surgery links with
unboundedly many components.

\begin{corollary}\label{cor:rank}
For all sufficiently large \(r\), a collection of links in \(S^3\)
distinguishing unitary modular categories of rank at most \(r\) must
contain a link with at least
\(\lfloor\sqrt{(\log_5 r)/2}\rfloor\) components. This holds even
for doubles of groups of exponent five with twists of order dividing five.
\end{corollary}
\begin{proof}
Take \(n=\lfloor\sqrt{(\log_5 r)/2}\rfloor\) and \(p=5\).
The ranks are at most the global dimension \(|G|^2\le r\).
\end{proof}

The topological consequence extends to marked surfaces. We take
orientation-preserving mapping classes preserving the framed markings
and their labels, with permutations of identical labels allowed.
\begin{corollary}\label{cor:surface}
The two linear unitary mapping class group representations on a surface
of genus \(g\) with \(s\) marked points, with corresponding simple labels,
are isomorphic if
\[
 2g+\max(1,s)<n.
\]
\end{corollary}
\begin{proof}
Centers have trivial anomaly. By the trace axiom of the
Reshetikhin--Turaev theory \cite{Tur,TV}, the character at a mapping
class is the invariant of its mapping torus with the marked trajectories.
Their complement fibers over the circle with fiber the punctured surface.
Its first homology has dimension at most one plus the first Betti number
of the fiber, giving the stated bound. Equation \eqref{eq:agreement}
identifies the characters. Take the compact closure of the joint image in
the product of the two unitary groups. The characters agree on this
closure by continuity, so the two representations are equivalent.
\end{proof}

\subsection{The obstruction to matching colors}

In the abelian construction of Luo and Tian, three fluxes may already
detect an alternating trilinear form. We instead arrange that its
pullback to a nonabelian group is a coboundary over every proper
subspace of the flux space. This alone would give too little control.
A trivializing cochain \(f\) changes the action of a centralizer on
a flux \(x\) by a ratio of its values on \((x,h)\) and \((h,x)\).
If the ratio depends on the subspace, different links may require
different matchings of the same simple objects.

For example, if a second layer \(W\) is central, the cochain
\(f(x,h)=B(\bar x,w_h)\) for a bilinear form \(B\) can have a nonzero
skew part even on a flux paired with a central element.
We add a third layer in which the bracket of any nonzero first-layer
element with any nonzero second-layer element is nonzero. This forces
the required symmetry on all commuting pairs. To prove separation we
then have to remove the effect of the third layer from the braid
calculation. Reflection cancels this layer and doubles the phase of the
cocycle.

\section{A three-step group and local cochains}

All vector spaces in the construction are over \(\kk\).
Let \(V\) have dimension \(n\), put \(B=V^*\), and regard
\(T\in\bigwedge^3 V\) as an alternating form on \(B\). Contraction
in the first argument is denoted by \(\iota_a\). Define
\[
 K=\{\iota_aT:a\in B\},\qquad
 W=(\textstyle\bigwedge^2 V)/K,\qquad [u,v]=u\wedge v\bmod K.
\]
The Jacobi map \(J:\bigwedge^3 V\to V\otimes W\) is
\[
 J(u\wedge v\wedge w)=u\otimes[v,w]+v\otimes[w,u]+w\otimes[u,v].
\]
Equivalently \(J(A)\) is the map \(a\mapsto \iota_a A\bmod K\)
from \(B\) to \(W\). In particular \(J(T)=0\).

\begin{lemma}\label{lem:T}
For every \(n\ge6\) there is a \(T\) with the following properties.
\begin{enumerate}
\item Every nonzero \(a\in B\) gives a form \(\iota_a T\) of rank
at least four.
\item If \(A\in\bigwedge^3 V\) and \(\iota_a A\in K\) for all \(a\)
in some hyperplane of \(B\), then either \(A=0\), or \(J(A)=0\)
and \(a\mapsto\iota_a A\) is injective on \(B\).
\end{enumerate}
\end{lemma}

\begin{proof}[Proof in dimensions \(n=3m\)]
This family suffices for unboundedness. The remaining dimensions are
treated in Appendix~\ref{app:forms}. Let \(E=\mathbb F_{p^m}\), \(m\ge2\),
take \(B=E^3\) over \(\kk\), and put
\[
 T(a,b,c)=\Tr_{E/\kk}\det_E(a,b,c).
\]
For \(a\ne0\), the radical of \(\iota_a T\) is \(Ea\):
if \(a,b\) are independent over \(E\), varying \(c\) gives every
determinant in \(E\), and the trace pairing is nondegenerate.
The rank is \(2m\).

On the given hyperplane \(H\) write \(\iota_a A=\iota_{h(a)}T\),
where \(h:H\to B\) is linear by injectivity. Alternation gives
\(T(h(a),a,c)=0\) for all \(c\), so \(h(a)\in Ea\).
Comparing \(h(a+b)\) with \(h(a)+h(b)\) for independent \(a,b\)
over \(E\) shows that \(h(a)=d a\) for a common \(d\in E\).
For collinear nonzero vectors, compare both with a third vector in
\(H\) off their line, possible since \(\dim H=3m-1>m\).
Thus \(A\) agrees with \(\Tr_{E/\kk}(d\det_E)\) on contraction by
every \(a\in H\). Their difference descends to the one-dimensional
space \(B/H\), hence vanishes. For \(d\ne0\) the contractions have
rank \(2m\) and all lie in \(K\).
\end{proof}

Two consequences will be used separately. First, \(\im J\) contains no
nonzero pure tensor, since a rank-one map \(B\to W\) vanishes on a
hyperplane. Second,
\begin{equation}\label{eq:Jinj}
 J|_{\wedge^3 U}\ \text{is injective for every proper } U<V.
\end{equation}
Indeed, any \(A\) in this kernel has all contractions in \(K\),
and it has a zero contraction by every covector annihilating \(U\).

\subsection{The third layer}

Write \(w=\dim W=\binom n2-n\). There is a quotient \(R\) of
\((V\otimes W)/\im J\) of dimension at most \(n+w-1\) in which every
nonzero pure tensor survives. To see this, choose a uniform random
linear map from the quotient to \(\kk^{n+w-1}\).
The probability of killing any such tensor is bounded by
\[
 \frac{(p^n-1)(p^w-1)}{(p-1)^2}\,p^{-(n+w-1)}
 <\frac{p}{(p-1)^2}<1,
\]
by counting pairs of lines. Take \(R\) to be the image of a successful
map. For a construction without the size bound one can simply keep
the entire quotient.

Define a graded Lie algebra \(V\oplus W\oplus R\) by the bracket on \(V\)
above, by \([v,w']\) equal to the image of \(v\otimes w'\) in \(R\),
and by skew symmetry, with brackets of total degree greater than three
zero. The Jacobi identity is precisely the relation imposed by \(J\).
In particular,
\begin{equation}\label{eq:nopure}
 v\ne0,\quad w'\ne0\quad\Longrightarrow\quad [v,w']\ne0.
\end{equation}
Let \(G\) be this vector space with the truncated
Baker--Campbell--Hausdorff product
\[
 x y=x+y+\tfrac12[x,y]
       +\tfrac1{12}\bigl([x,[x,y]]+[y,[y,x]]\bigr).
\]
The class-three formula is associative by Jacobi, and its denominators
are units since \(p\ge5\). Inverse is negation and powers are scalar
multiples. The commutator of a first- and a second-layer element is
their Lie bracket. Thus \(G\) has class three, exponent \(p\), and
order at most \(p^{2(n+w)-1}=p^{n(n-1)-1}\).
For \(x=(\bar x,w_x,r_x)\), the first coordinate is additive and
\begin{equation}\label{eq:second}
 w_{xy}=w_x+w_y+\tfrac12[\bar x,\bar y].
\end{equation}
The map \(D(x)=(-\bar x,w_x,-r_x)\) is an involutive automorphism.

Two elements commute exactly when their Lie bracket vanishes, by
subtracting the two product formulas. If \(\bar x\ne0\) and \(x,y\)
commute, then \(\bar x\wedge\bar y\in K\). A nonzero decomposable
bivector has rank two, so Lemma~\ref{lem:T} gives
\(\bar y=c\bar x\). The degree-three bracket is now
\([\bar x,w_y-cw_x]\), whence
\begin{equation}\label{eq:comm}
 xy=yx,\quad\bar x\ne0
 \quad\Longrightarrow\quad
 (\bar y,w_y)=c(\bar x,w_x)
 \quad\text{for some }c\in\kk.
\end{equation}

\subsection{Trivializations symmetric on commuting pairs}

Choose \(\tau\in\bigwedge^3 B\) with \(\tau(T)=1\), using the
natural exterior pairing. Let \(\zeta=\exp(2\pi i/p)\) and put
\begin{equation}\label{eq:omega}
 \omega(x,y,z)=\zeta^{\,\tau(\bar x,\bar y,\bar z)}.
\end{equation}
Trilinearity and additivity of the first coordinate make this a
normalized \(3\)-cocycle.

\begin{lemma}\label{lem:cochain}
For every proper subspace \(U<V\), put \(G_U=\{x:\bar x\in U\}\).
There is a normalized \(2\)-cochain \(f:G_U^2\to\kk\) such that
\[
 \delta f(x,y,z)=\tau(\bar x,\bar y,\bar z),\qquad
 f(x,y)=f(y,x)\ \text{if } xy=yx .
\]
\end{lemma}
\begin{proof}
By \eqref{eq:Jinj}, the functional \(3\tau|_{\wedge^3 U}\) factors
through \(J\) as a linear functional on \(U\otimes W\). Write this
functional as \(b:U\times W\to\kk\) and put \(u(a,b',c)=b(a,[b',c])\).
Thus
\begin{equation}\label{eq:cyclic}
 u(a,b',c)+u(b',c,a)+u(c,a,b')=3\tau(a,b',c).
\end{equation}
For \(a=\bar x,\ d=\bar y\), set
\[
 f(x,y)=2 b(a,w_y)+\tfrac23 u(a,a,d)+\tfrac13 u(d,a,d).
\]
Using \(\delta f=f(y,z)-f(xy,z)+f(x,yz)-f(x,y)\), the first term
contributes \(u(a,d,e)\) by \eqref{eq:second}, where \(e=\bar z\).
The coboundaries of \(u(a,a,d)\) and \(u(d,a,d)\) are respectively
\[
 -u(a,d,e)+u(d,e,a),\qquad -u(d,e,a)+u(e,a,d).
\]
This gives the asserted coboundary by \eqref{eq:cyclic}.
On commuting pairs with both first coordinates zero the cochain
vanishes. Otherwise \eqref{eq:comm}, interchanging the elements if
needed, makes the correction terms zero and the first term symmetric.
\end{proof}

\section{A single matching of all simple objects}

We record the center conventions to fix the phase in the separating
calculation. Put \(\C_s=\Z(\VectG_G^{\omega^s})\), \(s=0,1\), with
associator \(\omega^s\) from left to right parenthesization. We use
half-braidings \(X\otimes M\to M\otimes X\) for a central object \(M\).
Evaluating on a line in degree \(g\) gives maps
\(\rho_M(g):M_x\to M_{gxg^{-1}}\). The braiding is
\[
 c_{M,N}(m_x\otimes n_y)=\rho_N(x)n_y\otimes m_x.
\]
In particular \(\bar x\) is constant on each orbit of the grading.
The half-braiding identity reads
\begin{equation}\label{eq:proj}
 \rho_M(g)\rho_M(h)|_{M_x}
  =\zeta^{-3s\tau(\bar g,\bar h,\bar x)}\rho_M(gh)|_{M_x}.
\end{equation}
Indeed the path from \((g\otimes h)\otimes M_x\) that moves \(h\)
and then \(g\) across \(M\) uses associators with exponents
\(s\tau(\bar g,\bar h,\bar x)\), \(-s\tau(\bar g,\bar x,\bar h)\)
and \(s\tau(\bar x,\bar g,\bar h)\), all equal. Conversely these maps
with \(\rho_M(1)=1\) and \eqref{eq:proj} specify a half-braiding.
These are the usual twisted double formulas in this convention
\cite{KMS,LT}.

The canonical spherical structure has ordinary vector space traces:
duals of homogeneous lines use ordinary evaluation and coevaluation
since \(\omega(x,x^{-1},x)=1\), and the pivotal identification with
the double dual is the ordinary one. The center inherits this pivotal
structure. Closing one leg of the braiding yields the twist
\(\rho_M(x)\) on \(M_x\), since the relevant associators have dependent
first coordinates. Equation \eqref{eq:proj} shows that its \(p\)-th
power is the identity. These conclusions also apply to \(G_U\).

A simple central object is supported on one conjugacy class.
Over a representative \(x\), its fiber is an irreducible representation
of \(C_G(x)\) with multiplier given by \eqref{eq:proj}. For completeness,
one may choose a transporter from \(x\) to each point of its orbit.
The maps along the transporters identify all fibers with \(M_x\).
Any arrow then factors through an arrow of the stabilizer, and
\eqref{eq:proj} fixes the scalar for this factorization. Associativity
of these scalars is the \(2\)-cocycle identity, immediate from
bilinearity in \(\bar g,\bar h\) and invariance of \(\bar x\).
Thus a stabilizer representation reconstructs an object, and
intertwiners on the chosen fiber extend uniquely. The same description
holds on every orbit after restriction to a subgroup.

If \(\bar x=0\), the multiplier is trivial. If \(\bar x\ne0\),
every element of \(C_G(x)\) has first coordinate in \(\kk\bar x\)
by \eqref{eq:comm}. In both cases the multiplier on the centralizer
is trivial. Fixing representatives, define \(\Lambda\) by retaining
the conjugacy class and the ordinary irreducible centralizer
representation. It preserves the unit and dimensions. We call
\(\bar x\in V\) the flux of such a simple object.

\begin{lemma}\label{lem:restrict}
Let \(U<V\) be proper. Every link in \(S^3\) whose simple colors
have fluxes in \(U\) has identical evaluations under \(\Lambda\).
\end{lemma}
\begin{proof}
On the full subcategory of objects supported in \(G_U\), restriction
of the half-braiding to \(G_U\) gives a ribbon functor to
\(\Z(\VectG_{G_U}^{\omega^s|_{G_U}})\). The tensor products, associators,
braidings and pivotal maps on these graded spaces are unchanged.
By Lemma~\ref{lem:cochain} the identity on graded vector spaces
from the twisted to the untwisted category on \(G_U\), with tensor
constraint \(F(X)\otimes F(Y)\to F(X\otimes Y)\) equal to
\(\zeta^{f(x,y)}\) in degrees \(x,y\), is a monoidal equivalence.
Indeed its coherence identity is \(\delta f=\tau\) on first
coordinates. It induces a braided equivalence of centers. It preserves
the positive spherical structures, hence is ribbon. On the fiber of
degree \(y\), the induced map for \(h\in C_{G_U}(y)\) acquires the
factor
\[
 \zeta^{f(h,y)-f(y,h)}=1 .
\]

A conjugacy class of \(G\) can split into several \(G_U\)-orbits.
Consider any representative \(y=kxk^{-1}\) in the class, allowing
\(k\) outside \(G_U\). For \(h\in C_{G_U}(y)\), formula
\eqref{eq:proj} gives
\[
 \rho(h)\rho(k)|_{M_x}=\rho(k)\rho(k^{-1}hk)|_{M_x}.
\]
In fact both multipliers equal one since \(\bar h\) and
\(\bar x=\bar y\) are linearly dependent. The stabilizer
representations consequently agree on \emph{every} such orbit after
the equivalence. The restricted objects are isomorphic by the fiber
description above. Both functors preserve scalar ribbon evaluations,
which proves the claim.
\end{proof}

In particular any number of uses of fewer than \(n\) distinct simple
colors is allowed. The matching also preserves duality, for example
by equality of the Hopf-link matrices and charge conjugation.

\section{The homology of a link exterior}

To pass to general three-manifolds and to detect the difference at
the threshold, we use the same model of the Kirby color. For
\(\C_s\) define a graded object with basis \(e_{x,u}\), \(x,u\in G\),
of degree \(x\), and put
\begin{equation}\label{eq:regular}
 \rho(g)e_{x,u}=
 \zeta^{-3s\tau(\bar g,\bar u,\bar x)}
 e_{gxg^{-1},gu}.
\end{equation}
Equation \eqref{eq:proj} follows by multiplication. On the fiber
at \(x\) the centralizer acts by ordinary left translation, since
\(\bar g,\bar x\) are dependent there. This is
\([G:C_G(x)]\) copies of the regular representation of \(C_G(x)\).
Thus an irreducible with fiber \(P\) occurs
\([G:C_G(x)]\dim P\) times, exactly its categorical dimension.
This identifies the object with \(\Omega_s\) in Theorem~\ref{thm:main}.
For \(v\in V\) denote its summand with \(\bar x=v\) by \(\Omega_s(v)\).

Present \(M\) by integral surgery on an oriented framed link \(K\)
in \(S^3\), with \(L\) drawn in its complement. Such a diagram is
obtained by moving \(L\) off the surgery cores. In the surgery
formula \cite{Tur} the components of \(K\) have color \(\Omega_s\).
Both centers have positive total quantum dimension \(|G|\) and
trivial anomaly, so their normalization factors agree.
Expand each surgery color into the summands \(\Omega_s(v_i)\).
Use \(v_j\) also for the specified fluxes of the components of \(L\).
Let \(a_{ij}\) be the linking numbers in the combined diagram,
with diagonal entries the framings.

\begin{lemma}\label{lem:surgery}
A nonzero term in this expansion requires
\begin{equation}\label{eq:surgery}
 \sum_{j\in K\cup L} a_{ij}v_j=0\qquad(i\in K).
\end{equation}
\end{lemma}
\begin{proof}
Use a closed oriented braid diagram, allowing twist corrections to
the framing. Follow the coordinate \(\bar u\) of
\eqref{eq:regular} once around the \(i\)-th surgery component.
At a positive undercrossing with component \(j\) it gains \(v_j\).
At a negative undercrossing it gains \(-v_j\). The overpassing
coordinate is unchanged. These rules follow from the braiding and
its inverse on homogeneous vectors, also when the other strand is a
simple color. Associators are scalars. The sum of signed undercrossings
with a distinct component is its linking number: the signed
overcrossing and undercrossing sums agree by zero algebraic
intersection of the projected closed curves. Self-crossings contribute
the writhe, and each twist correction contributes its sign times
\(v_i\). In a diagonal term of the closure trace the initial coordinate
must return. This proves \eqref{eq:surgery}.
\end{proof}

Meridians of \(K\cup L\) freely generate the first homology of
their exterior. Filling the \(K\)-tori imposes exactly the relations
given by the surgery slopes, the rows of \eqref{eq:surgery}. Thus
the assignment of fluxes factors through a linear map
\[
 H_1(M\setminus L;\kk)\longrightarrow V .
\]
When \(b_p(M,L)<n\), all fluxes in a contributing term lie in a common
proper subspace. Decompose the \(\Omega_s(v_i)\) into matched simples
and apply Lemma~\ref{lem:restrict}. Terms violating
\eqref{eq:surgery} vanish in both categories. Summing proves
\eqref{eq:agreement}.

\section{A separating braid with exactly \texorpdfstring{\(n\)}{n} components}

On the tensor power \(\Omega_s^{\otimes n}\) all braid operators are
monomial in the basis \(\mathbf x,\mathbf u\) of \eqref{eq:regular}.
Their underlying permutations are the same for \(s=0,1\).
For \(s=0\) a positive generator acts on two consecutive decorated
entries by
\begin{equation}\label{eq:hurwitz}
 ((x,u),(y,t))\longmapsto
 ((xyx^{-1},xt),(x,u)).
\end{equation}
For \(s=1\) one also has the phase in \eqref{eq:regular} and the
associator phases from the chosen parenthesization. Products act
from right to left. We will compute the phase and the permutation
separately.

\subsection{The phase of a pure braid commutator}

For a pure braid \(P\), the rule \eqref{eq:hurwitz} and its inverse
give group words \(\lambda_i^P(\mathbf x)\) such that the \(i\)-th
entry is sent to
\[
 \left(\lambda_i^P x_i(\lambda_i^P)^{-1},\ \lambda_i^P u_i\right).
\]
Let \(M^P=(M^P_{ij})\) be the exponent sums of the variables \(x_j\)
in these words, reduced modulo \(p\). With \(v_i=\bar x_i\) put
\[
 q_i^P=\overline{\lambda_i^P}=\sum_j M^P_{ij}v_j .
\]
For pure braids \(M^{PQ}=M^P+M^Q\), since each \(x_i\) is conjugated.
For \(i<j\), let \(A_{ij}\) be the conjugate of \(\sigma_i^2\) by
\(\sigma_{j-1}\cdots\sigma_{i+1}\), with empty word for \(j=i+1\).
Its matrix has entries \(1\) at \(ij,ji\) and zero elsewhere.
Indeed a double crossing adds each of the two fluxes to the other
decoration, and conjugation only permutes the affected indices.
Equivalently these are the pairwise linking numbers with zero diagonal.

In the twisted category the phase of \(P\), written as an exponent
of \(\zeta\), has the form
\begin{equation}\label{eq:phase}
 c_P(\mathbf v)-3\sum_i \tau(q_i^P,\bar u_i,v_i).
\end{equation}
To verify this, follow one strand. Each undercrossing contributes
\(-3\tau(a,\bar u_i+d,v_i)\), where \(a\) is the signed flux of
the overpassing strand and \(d\) is the sum of all previous shifts
of that decoration. For the inverse crossing the same expression
holds with negative \(a\) by alternation. The quantities \(a,d\)
depend only on the flux tuple and the diagram. All associators
depend only on these fluxes as well. Summing gives
\eqref{eq:phase}, with no dependence of \(c_P\) on the higher
coordinates.

Under \(PQ\) the constant term in \eqref{eq:phase} is therefore
\[
 c_P+c_Q-3\sum_i\tau(q_i^P,q_i^Q,v_i).
\]
The two orders \(PQ,QP\) have the same total shifts.
For \([P,Q]=PQ(QP)^{-1}\) the difference of the constant terms
is the full phase exponent
\begin{equation}\label{eq:commphase}
 -6\sum_i\tau(q_i^P,q_i^Q,v_i).
\end{equation}
In particular for \(P=A_{ij}\) and \(Q=A_{jk}\) with \(i<j<k\)
the exponent is \(6\tau(v_i,v_j,v_k)\). For the mirror braids
both shifts are negated, so this exponent is unchanged.

\subsection{The second coordinate of a commutator}

In \(G/R\), equation \eqref{eq:second} implies
\[
 w_{\lambda_i^P}=\sum_j M^P_{ij}w_{x_j}+d_i^P(\mathbf v)
\]
for functions \(d_i^P\) of the fluxes alone. Conjugation by
\(\lambda_j^Q\) adds \([q_j^Q,v_j]\) to \(w_{x_j}\). Applying \(Q\)
and then \(P\) thus gives
\[
 d_i^{PQ}=d_i^P+d_i^Q+\sum_j M^P_{ij}[q_j^Q,v_j]
                      +\tfrac12[q_i^P,q_i^Q].
\]
The commutator has zero first shift, and its second shift is
\begin{equation}\label{eq:secondcomm}
 w_{\lambda_i^{[P,Q]}}=
 \sum_j\bigl(M^P_{ij}[q_j^Q,v_j]-M^Q_{ij}[q_j^P,v_j]\bigr)
       +[q_i^P,q_i^Q].
\end{equation}
Indeed \(PQ=[P,Q]QP\), and the first shift and exponent matrix of
the commutator vanish. For \([A_{ij},A_{jk}]\) the only possibly
nonzero entries in \eqref{eq:secondcomm}, in positions \(i,j,k\),
are
\[
 -[v_j,v_k],\qquad [v_i,v_k],\qquad -[v_i,v_j].
\]

Fix a basis \(e_1,\ldots,e_n\) of \(V\) with dual \(e^1,\ldots,e^n\).
Write
\[
 T=\sum_{i<j<k}t_{ijk}\,e_i\wedge e_j\wedge e_k,\qquad
 P_T=\prod_{i<j<k}[A_{ij},A_{jk}]^{\,t_{ijk}},
\]
using lexicographic order and representatives \(0,\ldots,p-1\).
Take \(v_i=e_i\). For every \(\mathbf x\) over these fluxes, the
first shifts of \(P_T\) are zero and the second shifts are
\(-\iota_{e^i}T\bmod K=0\). The composition rule above makes the second shifts additive
on products of commutators.
Consequently \(P_T\) fixes \(\mathbf x\) and translates each \(u_i\)
by a central element \(r_i(\mathbf x)\in R\). Its twisted exponent
is \(6\tau(T)=6\).

\subsection{Cancellation of the central translations}

Let \(P_T^*\) be the mirror obtained by replacing each generator
by its inverse without reversing the word. The third coordinates
of the translations have not been prescribed. We find a tuple
where the mirror contributes their inverses.

On decorated tuples write \(s_i=x_1\cdots x_{i-1}\) and define
\[
 I(\mathbf x,\mathbf u)_i=(s_i x_i^{-1}s_i^{-1},s_i u_i).
\]
The transformed prefixes are \(s_i^{-1}\), so \(I^2=1\).
This permutation intertwines the untwisted action of a generator
with that of its inverse. In fact, for incoming entries
\((x,u),(y,t)\) with preceding product \(s'\), the two compositions
\(I\sigma_i\) and \(\sigma_i^{-1} I\) both give
\[
 \bigl(s'xy^{-1}x^{-1}(s')^{-1},\,s'xt\bigr),\quad
 \bigl(s'xyx^{-1}y^{-1}x^{-1}(s')^{-1},\,s'xyx^{-1}u\bigr).
\]
Later prefixes are unaffected since \eqref{eq:hurwitz} preserves
the ordered product.

Apply \(D\) to all coordinates, and let \(J_0=D I\).
The automorphism \(D\) commutes with \(I\) and with the untwisted
braid action. Thus \(J_0\) is an involution conjugating the underlying
permutation of \(P_T\) to that of \(P_T^*\). Its action on
\(\mathbf x\) is independent of \(\mathbf u\) and preserves the
specified fluxes, since inversion and \(D\) each negate them.
One fixed tuple is explicit. Choose the successive prefixes
\[
 s_i=(e_1+\cdots+e_{i-1},0,0),\qquad
 x_i=s_i^{-1}s_{i+1}
\]
with \(1\le i\le n+1\) for the prefixes and \(1\le i\le n\)
for the degrees. Since \(D(s_i)=s_i^{-1}\), the transformed prefixes
\(D(s_i^{-1})\) are unchanged. On the decorations \(J_0\) acts
by \(u_i\mapsto D(s_i)D(u_i)\). It therefore conjugates a left
translation by \(r_i(\mathbf x)\) to one by
\(D(r_i(\mathbf x))=r_i(\mathbf x)^{-1}\), using centrality.

It follows that the underlying permutation of
\[
 Q_T=P_T^*P_T
\]
fixes every decoration over this tuple. Yet \eqref{eq:commphase}
gives twisted phase \(\zeta^{12}\) there. Over the tuple
\(x_i=1\) it fixes every decoration with phase \(1\).
These phases differ for \(p\ge5\).
The ordinary trace in the untwisted case counts all fixed basis
vectors. In the twisted case it sums complex numbers of modulus
one over the same fixed vectors, including the two distinct phases.
Strict triangle inequality proves the upper bound in
\eqref{eq:strict} for the closure
\(L_n\) of \(Q_T\). Its components have zero self-writhe since
the braid is pure with one strand per component, and its linking
matrix vanishes since it is a product of pure braid commutators.

The tensor of \(L_n\) alone recovers the dimensions via
\[
 F_{\C_s}(L_n;X,\ldots,X)=(\dim X)^n .
\]
Indeed, for a simple \(X\) of flux \(v\), all degrees occurring belong
to the subgroup with first coordinate in \(\kk v\). On this subgroup
the associator and the multipliers in \eqref{eq:proj} are trivial.
Its product has the two-step form \eqref{eq:second}, with first layer
\(\kk v\oplus W\) and second layer \(R\). Apply
\eqref{eq:secondcomm} to the first coordinates \(a_i=(v,w_i)\) in
these layers. The three translations for each commutator are central,
and their sum is
\[
 -[a_j,a_k]+[a_i,a_k]-[a_i,a_j]=0,
 \qquad [a_i,a_j]=[v,w_j-w_i].
\]
The mirror gives the same formula since both exponent matrices
change sign. By \eqref{eq:proj}, \(R\) acts by a single central
character on \(X\). Indeed its action preserves each degree and
commutes with every \(\rho(g)\), so Schur's lemma applies.
Thus the three scalars multiply to one on every
homogeneous tensor. Taking the trace proves the formula. In particular
any permutation matching this one tensor would already match the
dimension weights in \eqref{eq:strict}.

\section{A closed three-manifold separating an arbitrary finite family}

The twisted trace in \eqref{eq:strict} is nonzero. In fact its value
in \(\mathbb Z[\zeta]\) is congruent to \(1\) modulo \(2\).
To see this, write \(v_i=Ae_i\) with \(A\in\operatorname{End}(V)\),
and call \(A\) admissible if
\[
 (\textstyle\bigwedge^2 A)K\subseteq K.
\]
By \eqref{eq:secondcomm} the second shifts for \(P_T\) at these
fluxes are
\(-(\bigwedge^2 A)\iota_{e^i}T\bmod K\).
The mirror gives the same shifts. Since \(2\) is invertible, a
fixed basis vector for \(Q_T\) requires an admissible \(A\).

For such an \(A\), \(P_T\) fixes all degree tuples \(\mathbf x\)
above \(A\) and translates the decorations by
\(r(\mathbf x)\in R^n\). Write \(j\) for the involution on these
degree tuples induced by \(J_0\). Conjugation by \(J_0\) shows that
\(P_T^*\) translates at \(\mathbf x\) by \(-r(j\mathbf x)\).
Thus \(Q_T\) fixes every decoration over \(\mathbf x\) if
\(r(\mathbf x)=r(j\mathbf x)\), and none otherwise. The excluded
tuples occur in pairs under \(j\). Both the number of all degree
tuples above \(A\) and the number of decorations per tuple are odd.
Consequently every admissible \(A\) contributes an odd number of
fixed basis vectors, all with exponent
\[
 c(A)=12\tau\bigl((\textstyle\bigwedge^3 A)T\bigr)
\]
by \eqref{eq:commphase}.

Among admissible maps with \(c(A)=0\), the involution \(A\mapsto -A\)
fixes only the zero map. For \(c(A)\ne0\), admissibility implies
\[
 \iota_a((\textstyle\bigwedge^3 A)T)
   =(\textstyle\bigwedge^2 A)\iota_{A^*a}T\in K\qquad(a\in B).
\]
Thus \((\bigwedge^3 A)T\) is a nonzero element of \(\ker J\)
supported on \(\im A\), so \eqref{eq:Jinj} forces \(A\) to be invertible.
Every \(T\) used here is fixed by \(\bigwedge^3 S\) for a nonidentity
linear involution \(S\) of \(V\). It suffices to dualize involutions of \(B\) preserving the form.
In \(E^3\) negate the first two coordinates. In the matrix construction
negate the \(X,Y\) summands, and in dimension ten send \((t,u)\)
to \((t,-u)\). In dimension seven use
\(\operatorname{diag}(1,-1,-1,1,1,-1,-1)\), and in dimension eight
conjugate by \(\operatorname{diag}(-1,1,1)\).
Since \((\bigwedge^2 S)K=K\), the involution \(A\mapsto AS\)
pairs admissible maps without fixed points at each nonzero exponent.
This pairing takes place on the index set of flux maps. No action
of \(S\) on the quotient \(R\) is needed.

In the fixed-vector sum, an odd number of terms have exponent zero
and an even number have each other exponent. This
proves the claimed congruence and hence nonvanishing, since the
minimal polynomial \(1+X+\cdots+X^{p-1}\) of \(\zeta\) forces the
coefficients of a vanishing sum of this form to be equal.
This completes the proof of Theorem~\ref{thm:main}, subject only to
the alternating forms constructed in the appendix.

\begin{corollary}\label{cor:families}
For fixed \(p\ge5\), \(n\ge6\) and any \(N\ge2\) there are \(N\)
pairwise braided-inequivalent twisted doubles on one group of exponent
\(p\) and class three, with common labels satisfying
\eqref{eq:agreement}. The single closed three-manifold obtained by
zero surgery on \(L_n\) distinguishes all of them. The tensor of
\(L_n\) alone also distinguishes them.
\end{corollary}
\begin{proof}
Let \(M_n\) be this manifold. Both centers have the same total
dimension and trivial anomaly, so
\[
  0<|Z_{\C_1}(M_n)|<|Z_{\C_0}(M_n)|.
\]
Take \(N-1\) Deligne factors, of which \(j\) are \(\C_1\) and the
others \(\C_0\), for \(0\le j<N\). The products are centers of
pointed categories on \(G^{N-1}\) with the product cocycles.
Their label matchings and surgery invariants factor coordinatewise.
The absolute values at \(M_n\) form a strictly decreasing geometric
progression. The diagonal formula for \(L_n\) is multiplicative
as well, so the dimension weights in each surgery sum are determined
by this one tensor.
\end{proof}

\appendix
\section{Alternating forms in the remaining dimensions}\label{app:forms}

We prove Lemma~\ref{lem:T} in all dimensions left by the determinant
construction. In each case the first assertion of the lemma gives,
under its second hypothesis, a unique linear map \(h:H\to B\)
on the specified hyperplane such that
\begin{equation}\label{eq:h}
 \iota_a A=\iota_{h(a)}T\quad(a\in H),\qquad
 T(a,h(a),b)=0\quad(a\in H,\ b\in B).
\end{equation}
If \(h\) is scalar, \(A\) is the same scalar multiple of \(T\),
since contraction by \(H\) determines a three-form.

\subsection{Dimensions at least nine}

For odd \(n\) let \(d=3\), and for even \(n\) let \(d=4\).
Write \(n=d+2m\), so \(m\ge d\) for odd \(n\ge9\) and even
\(n\ge12\). Dimension ten is treated below.
Let \(P\) be the cyclic permutation matrix on \(m\) coordinates and
let \(D_0\) have diagonal \(0,1,\ldots,d-1,0,\ldots,0\).
Use the matrix space
\[
 X=\langle 1,D_0,\ldots,D_0^{d-2},P\rangle,\qquad
 B=X\oplus Y\oplus Z,\qquad Y=Z=\kk^m ,
\]
where \(1\) denotes the identity matrix. Its dimension is \(d\)
by the distinct diagonal values. Define \(T(x,y,z)=y^{\mathsf t}xz\)
for \(x\in X,y\in Y,z\in Z\), extend by alternation, and set
all entries with two arguments from the same summand to zero.

All nonzero slices of this trilinear tensor in any one argument
have matrix rank at least two. For \(x\in X\) a nonzero diagonal
polynomial of degree at most \(d-2\) has at least two nonzero entries.
A matrix with nonzero coefficient of \(P\) has nullity at most one
by the successive equations around the cycle. For a slice at
\(z\ne0\), rank one would give a common eigenvector of \(P,D_0\),
since \(1\in X\). An eigenvector of the cycle has all entries nonzero,
which is incompatible with \(D_0\). The transpose argument treats
\(y\). Restricting \(\iota_a T\) to the two other summands for any
nonzero component of \(a\) proves the rank-four bound.

We next show that \(A\) in \eqref{eq:h} also vanishes on repeated
summands. Denote any one of \(X,Y,Z\) by \(S\). For \(a,a'\in S\)
the functional \(A(a,a',-)\) annihilates \(H\), by
\eqref{eq:h}. If \(S\) is not contained in \(H\), taking
\(a\in S\setminus H\) forces that functional to vanish since
it annihilates \(a\) too. Such \(a\) span \(S\). If \(S\subset H\),
fix \(a\in S\). The bilinear form
\(A(a,-,-)|_{S\times B}=T(h(a),-,-)|_{S\times B}\) has rank at
most one, as its rows annihilate \(H\). Any nonzero component of
\(h(a)\) outside \(S\) would give a rank-at-least-two slice on
\(S\) and the remaining summand. Hence this restriction is zero.

At least two of the three projections of \(H\) onto the summands
are surjective. Indeed, failure for \(S\) forces the equation
of \(H\) to involve \(S\) alone. For any surjective projection to
\(S\), evaluating \eqref{eq:h} on the other two summands shows that
the \(S\)-component of \(h(a)\) depends linearly only on \(a_S\):
a zero \(a_S\) gives a zero slice and hence a zero component.
Consequently at least two of the following expressions hold for
the same trilinear form \(A(x,y,z)\), with linear endomorphisms
\(L_X,L_Y,L_Z\) on the indicated spaces:
\[
 y^{\mathsf t}L_X(x)z,\qquad
 y^{\mathsf t}L_Y^{\mathsf t}xz,\qquad
 y^{\mathsf t}x L_Z z.
\]
If the last two hold, evaluation at \(1\) gives
\(L_Y^{\mathsf t}=L_Z\), commuting with \(P,D_0\). Such a matrix
is scalar, since it preserves the one-dimensional eigenspace of \(D_0\)
for \(1\), and its translates by \(P\) give a basis.
If the first two hold, \(C=L_Y^{\mathsf t}\) satisfies \(CX\subset X\).
Then \(C\in X\) and \(CP\in X\). Writing \(C\) as a diagonal plus
a multiple of \(P\), the \(P^2\) positions force that multiple to
vanish, and the \(P\) positions require a constant diagonal.
Likewise \(XC\subset X\) forces \(C\) scalar for the first and
third expressions. This proves \(A\in\kk T\).

\subsection{Dimension ten}

Let \(E=\mathbb F_{p^2}\), \(B=E\oplus E^4\), and let \(\psi\)
be a nondegenerate alternating \(E\)-bilinear form on \(E^4\).
Take \(T\) to be the trace to \(\kk\) of the \(E\)-form
\(dt\wedge\psi\), where \(dt\) is the first projection.
For \(a=(t,u)\) with \(t\ne0\), the radical of \(\iota_aT\)
is \(Ea\). Indeed, for \(b=(s,v)\) in the radical, testing
against \((0,z)\) gives \(tv-su=0\) by nondegeneracy.
For \(a=(0,u)\ne0\), the map \(z\mapsto\psi(u,z)\) is onto \(E\),
so the pairing between \(E\) and \(E^4\) in \(\iota_aT\) has
rank two over \(\kk\), giving alternating rank four.

Every hyperplane \(H\) meets the set \(t\ne0\), and the vectors
of \(H\) in that set span \(H\). On them \(h(a)\in Ea\).
For two \(E\)-independent such vectors \(a,b\), replace \(b\) by
a nonzero \(\kk\)-multiple if necessary so that \(a+b\) still has
nonzero first coordinate. Linearity gives the same scalar on both.
For dependent vectors compare with a third vector of this set off
their line. Hence \(h(a)=ca\) on \(H\) for some \(c\in E\), and
\(A=\Tr_{E/\kk}(c\,dt\wedge\psi)\). For \(c\ne0\), its contractions
are those of \(T\) at \(ca\), proving the assertion.

\subsection{Dimension seven}

Use the ordinary dot product on \(\kk^7\), with dual coordinates
\(b^i\), and take
\[
 T=b^{123}+b^{145}+b^{167}+b^{246}
       -b^{257}-b^{347}-b^{356},
 \qquad b^{ijk}=b^i\wedge b^j\wedge b^k .
\]
Write \(x\times y\) for the vector with dot product \(T(x,y,z)\)
against \(z\). The identity
\[
 x\times(x\times y)=(x\cdot y)x-(x\cdot x)y
\]
holds over \(\kk\). One direct verification is to form the skew
matrix \(C(x)\) of \(y\mapsto x\times y\). Its upper triangular
entries, row by row, are
\[
\begin{array}{rrrrrr}
 -x_3& x_2&-x_5& x_4&-x_7& x_6\\
 &-x_1&-x_6& x_7& x_4&-x_5\\
 && x_7& x_6&-x_5&-x_4\\
 &&&-x_1&-x_2& x_3\\
 &&&& x_3& x_2\\
 &&&&&-x_1
\end{array}
\]
and their row products give
\(C(x)C(x)^{\mathsf t}=(x\cdot x)1-xx^{\mathsf t}\).

For \(x\cdot x\ne0\) the kernel is \(\kk x\). If \(x\ne0\)
is isotropic, every vector of the kernel is isotropic, by applying
the nonisotropic conclusion with the arguments exchanged. A totally
isotropic subspace has dimension at most three, proving the rank
bound also here. On a hyperplane \(H\) the quadratic form is not
identically zero. The identity \(a\times h(a)=0\) extends to the
algebraic closure by polarization. On the dense set of nonisotropic
points of \(H\) we have \(a\wedge h(a)=0\), hence this holds
identically. Linearity makes \(h\) scalar.

\subsection{Dimension eight}

Take \(B=\mathfrak{sl}_3(\kk)\) and \(T(x,y,z)=\tr(x[y,z])\).
The trace pairing on \(B\) is nondegenerate since \(p\ne3\).
The radical of \(\iota_x T\) is the centralizer of \(x\) in \(B\).
Over the algebraic closure a nonscalar three-by-three matrix has
centralizer of dimension at most five in the full matrix algebra.
Indeed a cyclic matrix has the three-dimensional polynomial
centralizer, and the noncyclic nonscalar types are a diagonal
matrix of multiplicities \(2,1\) or a scalar plus a nilpotent
of type \(2,1\). Both have five-dimensional centralizer by the
block equations. Passing to trace zero removes one dimension.
Thus the rank is at least four for \(x\ne0\).

By \eqref{eq:h}, \([a,h(a)]=0\) on \(H\), also after extension
to the algebraic closure by polarization. For a cyclic matrix
\(a\in H\) we can therefore write uniquely
\[
 h(a)=f(a)a+g(a)\left(a^2-\tfrac13\tr(a^2)1\right).
\]
The noncyclic locus in \(B\) has dimension at most five. Indeed
each noncyclic matrix is a scalar plus a matrix of rank at most one,
and trace zero specifies the scalar uniquely from that matrix.
Rank-one matrices have dimension \(3+3-1=5\).
The exceptional locus thus has codimension at least two in \(H\),
of dimension seven.

Solving two coordinate equations wherever their minor is nonzero
shows that the rational functions \(f,g\) are regular on the cyclic
locus of \(H\). They are polynomials, since a nonconstant denominator
in reduced form would give a pole along a hypersurface, which
cannot lie in the exceptional locus. Under \(a\mapsto ta\) the
degrees of \(f,g\) are respectively \(0,-1\) by uniqueness.
Thus \(g=0\) and \(f\) is constant. The scalar descends to \(\kk\).
This finishes the proof of Lemma~\ref{lem:T}.

\section*{Acknowledgment}
I asked for a complete solution to a problem with a documented
history of partial results and for independent checks of the proof. Astra, an AI assistant from OpenAI, identified the finite-link question, developed the
three-step group and braid constructions, checked the arguments and
prepared the manuscript. During a separate review, Astra also found
the diagonal formula and the parity argument for nonvanishing. I thank the authors of \cite{LT} for the
restriction argument that motivated the comparison of colors.

\end{document}